\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The triangle condition for nearest-neighbor bond percolation in ten dimensions},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\title{The triangle condition for nearest-neighbor bond percolation in ten dimensions}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove the critical triangle condition for independent nearest-neighbor bond percolation on $\mathbb{Z}^{10}$. By the theorem of Barsky and Aizenman, the probability that the critical cluster of the origin has at least $n$ sites is then of order $n^{-1/2}$. Hara and Slade proved the triangle condition in sufficiently high dimensions (later announcing $d\ge19$), and Fitzner and van der Hofstad proved it for $d\ge11$; dimensions $7$, $8$ and $9$ remain open. Instead of the lace expansion, we track how fast the reciprocal of the expected cluster size $\chi(p)$ decreases as edges open at constant rate. If this rate stays bounded away from zero up to $p_c$, a smoothed four-point loop diagram has finite integral and so does the triangle sum, reducing the proof to a polynomial inequality and path-counting estimates at $p=1/19$. Two independent programs verify the finite inequalities by exact arithmetic and rigorous outward rounding.

This work has not yet been reviewed by experts. The proof, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}


\section{Introduction}
The triangle condition $\nabla(p_c)<\infty$ of Aizenman and Newman~\cite{AN} implies that percolation has mean-field critical exponents.
We prove it for independent nearest-neighbor bond percolation on $\mathbb Z^{10}$, so the susceptibility, critical cluster-size tail and percolation-probability exponents take their mean-field values ($\gamma=1$, $\delta=2$, $\beta=1$) there.
In this model, each nearest-neighbor edge of $\mathbb Z^{10}$ is independently open with probability $p$ and closed otherwise.
Write $o\leftrightarrow x$ when an open path joins the origin $o$ to $x$, and let $\mathcal C$ be the open cluster of $o$.
The two-point function and susceptibility are
$\tau_p(x)=\mathbb P_p(o\leftrightarrow x)$ and $\chi(p)=\mathbb E_p|\mathcal C|=\sum_{x\in\mathbb Z^{10}}\tau_p(x)$,
and the critical probability is $p_c=\inf\{p:\mathbb P_p(|\mathcal C|=\infty)>0\}$.

\begin{theorem}\label{thm:main}
For independent nearest-neighbor bond percolation on $\mathbb Z^{10}$, the triangle diagram at criticality is finite:
\[
 \nabla(p_c):=\sum_{x,y\in\mathbb Z^{10}}\tau_{p_c}(x)\tau_{p_c}(y-x)\tau_{p_c}(y)<\infty .
\]
\end{theorem}

Note that $\nabla(p)=\tau_p^{*3}(o)$, where $*$ denotes convolution. Combining Theorem~\ref{thm:main} with Aizenman and Newman~\cite{AN} and Barsky and Aizenman~\cite{BA} yields the mean-field scaling estimates:

\begin{corollary}\label{cor:mf}
For independent nearest-neighbor bond percolation on $\mathbb Z^{10}$,
\[
 \mathbb E_p|\mathcal C|\asymp(p_c-p)^{-1}\ (p\uparrow p_c),\qquad
 \mathbb P_{p_c}(|\mathcal C|\ge n)\asymp n^{-1/2}\ (n\ge1),\qquad
 \mathbb P_p(|\mathcal C|=\infty)\asymp p-p_c\ (p\downarrow p_c).
\]
\end{corollary}

Here $\asymp$ means equal up to positive constant factors; for explicit upper bounds in terms of $\nabla(p_c)$, see Hutchcroft~\cite[Corollary~1.2 and Theorem~1.3]{Hutch}. As a byproduct, $p_c(\mathbb Z^{10})<27/500$.

Mean-field behavior is predicted for all $d>6$~\cite{AN,HS}.
Hara and Slade~\cite[Theorem 1.1]{HS} proved the triangle condition
for nearest-neighbor percolation in sufficiently high dimension and for
sufficiently spread-out models in every $d>6$, later announcing $d\ge19$ for nearest neighbors~\cite[Theorem~2.7]{HS94}.
For nearest neighbors in $d\ge11$, Fitzner and van der Hofstad~\cite[Theorem 1.1]{FH}
used the nonbacktracking lace expansion to prove an infrared bound
$\widehat\tau_{p_c}(k)=O(|k|^{-2})$, whose cube is integrable near $0$ for $d>6$.
Blanc-Renaudie~\cite[Theorem~1.1 and Corollary~1.2]{BR} proved for every $d>6$ that $\tau_{p_c}(x)\sim A|x|^{2-d}$ holds if and only if $\tau_{p_0}(x)\le C|x|^{2-d}$ for all $x\ne o$ at some $p_0<p_c$ whose susceptibility exceeds a computable threshold $f(C)$ (not computed explicitly), making mean-field behavior semi-decidable; our criterion uses explicit integrated and Fourier quantities at $p_0=1/19$.
Together with Fitzner and van der Hofstad, Theorem~\ref{thm:main} gives the triangle condition for nearest neighbors in all $d\ge10$; dimensions $7$, $8$ and $9$ stay open, and the pointwise asymptotics of $\tau_{p_c}$, proved by Fitzner and van der Hofstad for $d\ge11$, lie outside our theorem.

\paragraph{Proof overview.}
In dimension ten, the lace expansion of Fitzner and van der Hofstad stops because its weighted open bubbles (lace-expansion diagrams carrying the spatial weight $|x|^2$) become too large~\cite[Section~2]{FH}.
Instead, we couple all $p$ by giving each bond an independent rate-$1/20$ exponential clock ($p=1-e^{-t/20}$), tracking the decrease rate $R=-d(1/\chi)/dt$ of $1/\chi$ and $\Gamma$, the fourfold convolution of $\tau_p$ smoothed by two lattice steps.
Proposition~\ref{prop:mergers} shows $R$ drops by at most $3\int\Gamma\,dt$; while $R\ge b>0$, Proposition~\ref{prop:joining} and Lemma~\ref{lem:poly} bound $\int\Gamma\,dt$ by the initial state, so $R$ never drops to $b$ before $p_c$, and since the $t$-derivative of $\nabla(p)=\tau_p^{*3}(o)$ is at most $60\Gamma$, $\nabla(p_c)<\infty$ (Proposition~\ref{prop:continuation}).
Under an infrared bound, $\Gamma$ is finite only for $d>8$, and with the parameters and estimates used here the margins do not close in $d=9$.

The hardest step is verifying the starting condition at $p_0=1/(2\cdot 10-1)=1/19$, where nonbacktracking walks dominate connections: Fitzner and van der Hofstad start their bootstrap there, and Hara and Slade's method, also described in Section~2 of that paper, integrates Russo's bound~\eqref{eq:1} in $p$ from this point.
Section~\ref{sec:proof} and Appendices~\ref{app:dfs}--\ref{app:cost} establish the starting bounds at $p_0=1/19$, and Section~\ref{sec:verify} describes the two independent exact-arithmetic programs that verify all finite inequalities.

\section{Preliminaries}\label{sec:prelim}
Write $J$ for the uniform step law on the 20 neighbors of $o$, $e$ for one such neighbor and $*$ for
convolution, omitting $p$ when clear. Paths of length zero are allowed.
A deleted site is connected to nothing, not even to itself; a path, cluster or event occurs
\emph{off} a set of vertices or edges when it takes place in the graph with that set deleted.
To \emph{expose} a cluster or event means to condition on the exact set of open and closed edges
that determine it; edges not examined by that exposure are \emph{fresh} (independent of it).
Couple all $p\in[0,1)$ by giving each bond an independent exponential clock of rate $1/20$, so each bond is open at time $t=-20\log(1-p)$ with probability $p=1-e^{-t/20}$.
Put $R=\dot\chi/\chi^2$ and $\Gamma=(J*J*\tau^{*4})(o)$, where dots denote $t$-derivatives.
For $k\in[-\pi,\pi]^{10}$ we integrate against normalized Lebesgue measure and set
\[
 \widehat g(k)=\sum_x g(x)e^{ik\cdot x},\quad
 \lambda=\widehat J=\tfrac1{10}\sum_i\cos k_i,\quad
 \sigma=1-\lambda,\quad h=\widehat\tau/\chi,\quad
 U_j=\int\lambda^2 h^j .
\]

We use the Harris inequality~\cite{Harris,FKG}, the van den Berg--Kesten (BK) inequality~\cite{BK},
and sharpness of the phase transition, $\chi(p)<\infty$ for $p<p_c$
(Aizenman--Barsky~\cite{AB}, Menshikov~\cite{Men}; see also Duminil-Copin and
Tassion~\cite[Theorem 1.1]{DT} for nearest-neighbor Bernoulli percolation).

Delete the bond $oe$, and let $\Pi_e(x,y)$ be the probability in the resulting law that $o\not\leftrightarrow e$ and the clusters of $o,e$ contain $x,y$ respectively.
By Russo's formula~\cite{Russo} and finite-box exhaustion (Appendix~\ref{app:prelim}),
$\tau_p$ is differentiable in $\ell^1$ on $(0,p_c)$ (allowing termwise differentiation of
$\chi$, finite convolution powers and $U_j$), $R>0$, and for $e$ uniform,
\begin{equation}\label{eq:1}
 \dot\tau(z)=(1-p)\mathbb E_e\sum_x \Pi_e(x,x+z)
       \le (J*\tau*\tau)(z).
\end{equation}

Set $\mathbb E_{\rm bias}F=\mathbb E[|\mathcal C|F]/\chi$ for the size-biased expectation and $\phi(k)=|\mathcal C|^{-1}\sum_{x\in\mathcal C} e^{ik\cdot x}$ for the cluster Fourier average.
Expanding the double sum gives $h(k)=\mathbb E_{\rm bias}|\phi(k)|^2\in[0,1]$, and convexity plus Jensen's inequality (Appendix~\ref{app:prelim}) yield
\begin{equation}\label{eq:2}
 h(2k)\ge f(h(k)),\qquad f(z)=(2z-1)_+^2.
\end{equation}

\section{Rate of decrease of the inverse susceptibility}\label{sec:mergers}

\begin{proposition}[Cluster mergers]\label{prop:mergers}
On any compact subcritical time interval,
\begin{equation}\label{eq:3}
 R(t_2)-R(t_1)\ge -3\int_{t_1}^{t_2}\Gamma\,dt .
\end{equation}
\end{proposition}
\begin{proof}
Work in a finite box $\Lambda$ of $|\Lambda|$ vertices with free boundary conditions, keeping
only bonds with both endpoints inside. A subscript $\Lambda$ denotes
the spatially averaged susceptibility and its rate.
For distinct open clusters $A,B$ write $s_A=|A|$ and
$r_{AB}=\sum_{x\in A,y\in B}J(y-x)$. All bonds joining them are closed,
so the unordered pair merges at rate $r_{AB}$. Using ordered sums,
\[
\begin{aligned}
 |\Lambda|\chi_\Lambda &=\mathbb E\sum\nolimits_A s_A^2,\qquad
 |\Lambda|\dot\chi_\Lambda =\mathbb E\sum_{A\ne B}s_A s_B r_{AB},\\
 |\Lambda|\ddot\chi_\Lambda &=
  2\mathbb E\sum_{A,B,C\ {\rm distinct}}s_A s_C r_{AB}r_{BC}
  -\mathbb E\sum_{A\ne B}s_A s_B r_{AB}^2 .
\end{aligned}
\]
Merging $A$ and $B$ erases both mutual terms and adds
$2s_C(s_A r_{BC}+s_B r_{AC})$ for each other cluster $C$.

Expose the middle cluster $B$ as a deterministic set; outside $B$, the bonds are fresh.
Set $d_B(x)=\sum_{y\in B}J(x-y)$, $f_B(x)=\mathbb E_B|\mathcal C(x)|$ in this exterior, and
$F_B=\sum_{x\notin B}d_B(x)f_B(x)$, so that $|\Lambda|\dot\chi_\Lambda=\mathbb E\sum_B s_B F_B$.
Replacing the two exterior cluster sizes in the triple sum by independent copies without
distinctness gives $\mathbb E\sum_B F_B^2\ge |\Lambda|\dot\chi_\Lambda^2/\chi_\Lambda$ by Cauchy--Schwarz.

We show that this replacement changes the triple sum by at most $|\Lambda|\chi^2\Gamma$.
Fix exterior sites $x,z$ and expose $A=\mathcal C(x)$ in the exterior of $B$.
Enforcing distinctness replaces $f_B(z)$ by the expected cluster size of $z$ off $A$ (zero if $z\in A$).
Splitting a fresh path from $z$ at a visit to $A$ and applying BK bounds the difference against
$f_B(z)$ by $\chi\sum_{u\in A}\tau(u-z)$.
Moreover, splitting a tree connecting $x,u$ and a target vertex at its branch point, applying BK
to the three arms (empty arms allowed) and summing over targets yields
$\mathbb E_B[|\mathcal C(x)|\,{\bf1}_{u\in\mathcal C(x)}]\le \chi\tau^{*2}(u-x)$.
Summing over $u$ shows that for fixed $x,z$ the replacement changes the expectation by at most
$\chi^2\tau^{*3}(z-x)$ before multiplying by $d_B(x)d_B(z)$.
Summing over $B$ contributes at most $\tau(y-y')$ for the two contact sites $y,y'\in B$.
Summing over contacts, extending differences to $\mathbb Z^{10}$ and dividing by $|\Lambda|$ bounds the
change per vertex by $\chi^2(J*J*\tau^{*3}*\tau)(o)=\chi^2\Gamma$.

We next show that the negative term in $|\Lambda|\ddot\chi_\Lambda$ is at most $|\Lambda|\chi^2\Gamma$.
Fix both contacts $(x,y),(x',y')$ from $A$ to $B$ and one target vertex per cluster.
The two three-point trees are edge-disjoint, so BK and the same branch sum bound the sum over
targets by $\chi^2\tau^{*2}(x-x')\tau^{*2}(y-y')$; summing over contacts gives at most
$\chi^2\Gamma$ per vertex. Since
$\dot R_\Lambda=(\ddot\chi_\Lambda-2\dot\chi_\Lambda^2/\chi_\Lambda)/\chi_\Lambda^2$,
twice the first bound plus the second gives $\dot R_\Lambda\ge -3(\chi/\chi_\Lambda)^2\Gamma$;
integrating and exhausting by cubes (Appendix~\ref{app:prelim}) gives \eqref{eq:3}.
\end{proof}

\section{Joining-bond decomposition}\label{sec:joining}
Write $\tau^{[i]}$ for the full connection probability from root $i$ ($i=0$ for $o$, $i=1$ for $e$).
With the bond $oe$ absent, let $S$ be the probability that $o\leftrightarrow e$, let $\xi_i(x)$ be
the probability that root $i$ reaches $x$ while $o\not\leftrightarrow e$, and let $\zeta(x)$ be the probability
that both roots reach $x$. Put $\eta_i=\xi_i+\zeta$; restoring $oe$ gives
$\tau^{[i]}=\xi_i+p\xi_{1-i}+\zeta$. Set
$\Delta(x,y)=(\xi_0(x)\eta_1(y)+\eta_0(x)\xi_1(y))/2-\Pi_e(x,y)$.

For an even nonnegative summable kernel $K$ with nonnegative Fourier transform (or $K\equiv1$),
write $\langle\!\langle a,b\rangle\!\rangle_K$ for $\sum_{x,y}a(x)b(y)K(y-x)$ averaged over $e$,
and $\langle\!\langle\Delta\rangle\!\rangle_K$ analogously.
Let $\alpha=(1-p)/(1+p)^2$ and $\psi=(\tau^{[0]}+\tau^{[1]})/2$.
Write $A_o$ for the cluster of $o$ with $oe$ absent, and $\delta(A_o)$ for the drop in the
expected cluster size at $e$ when the sites of $A_o$ are deleted in an independent sample with
$oe$ absent. Define $\theta=(1-p)\omega+p\omega^2$, where
\[
 M=\frac{\mathbb E[|A_o|{\bf1}_{e\in A_o}]}{\chi},\qquad
 D=\frac{\mathbb E[|A_o|{\bf1}_{e\notin A_o}\delta(A_o)]}{\chi^2},\qquad
 \omega=\frac{2S}{1+p+(1-p)S}.
\]

\begin{proposition}[Joining bond]\label{prop:joining}
For every such kernel $K$,
\begin{equation}\label{eq:4}
\begin{aligned}
 \langle\!\langle\tau^{[0]},\tau^{[1]}\rangle\!\rangle_K-\alpha^{-1}\sum_x K(x)\frac{d\tau(x)}{dt}
 &=p\langle\!\langle\xi_0-\xi_1,\xi_0-\xi_1\rangle\!\rangle_K+(1+p)^2\langle\!\langle\Delta\rangle\!\rangle_K\\
 &\quad +(1-p)\langle\!\langle\zeta,\psi\rangle\!\rangle_K+p\langle\!\langle\zeta,\zeta\rangle\!\rangle_K.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:5}
 \sum_x K(x)\frac{d\tau(x)}{dt}\le\alpha(1-\theta)\sum_x K(x)(J*\tau*\tau)(x),
\end{equation}
and for $K\equiv1$,
\begin{equation}\label{eq:6}
 R=\alpha(1-\rho),\qquad \rho=(1-p)M+pM^2+(1+p)^2D.
\end{equation}
\end{proposition}
Thus \eqref{eq:5} bounds the $t$-derivative of any $K$-weighted two-point sum by $\alpha(1-\theta)$ times the $K$-weighted bubble, and \eqref{eq:6} gives an exact formula for $R$. Proposition~\ref{prop:joining} follows from expanding \eqref{eq:1}, positive semidefiniteness, and the Harris inequality $\zeta\ge S(\xi_0+\xi_1+\zeta)$ (full proof in Appendix~\ref{app:prelim}).

\section{The continuation criterion}\label{sec:continuation}
Fix $p_0=1/19=1/(2\cdot 10-1)$, $p_1=27/500$, the slack factor $r=47/50$, and the $U_4$-weight $\kappa=990000$.
Here $20p_0=1+19p_0^2$ (used in Appendix~\ref{app:mark}), while $p_1,r,\kappa$ and the degree-$60$ polynomial $P$ below (coefficients $c_j,a_j$ in Appendix~\ref{app:polynomial}) are chosen so that \eqref{eq:7} and \eqref{eq:9} hold with margin.
A subscript zero denotes values at $p_0$. Set $Y=\sum c_j U_j$.
Eighteen edge-disjoint three-edge detours around squares give $S(p_0)\ge s_0=1-(1-p_0^3)^{18}$. Put
\[
 \omega_-=\frac{2s_0}{1+p_1+(1-p_1)s_0},\qquad
 b=r\alpha(p_0)(1-(1-p_1)\omega_--p_1\omega_-^2).
\]

\begin{proposition}[Continuation]\label{prop:continuation}
If $p_0<p_c$, $20(p_1-p_0)b\chi_0>1$ and $R_0>b+3\chi_0^3Y_0/(\kappa b)$, then $\nabla(p_c)<\infty$.
\end{proposition}
The three hypotheses ensure that $p_0$ is subcritical, $\chi_0$ is large enough to force $p_c<p_1$, and the initial rate $R_0$ exceeds $b$ by more than the total possible drop.

Define $P(z,s)=\sum c_j(j-3-jsz/r)z^j-\kappa z^4$, $Q(z)=\sum a_j z^j$, and $E(z)=\sum j c_j z^{j+1}/r$.
All listed $c_j$ and $a_j$ are positive (Appendix~\ref{app:polynomial}), with $c_j=0$ for $j<4$ and $Q(0)=0$; hence $E\ge0$, $Q$ is nonnegative and nondecreasing on $[0,1]$, and $Y\ge0$.

\begin{lemma}[Integrated polynomial bound]\label{lem:poly}
For $p_0\le p<p_c$ we have $\int\lambda^2 P(h,\lambda)\ge0$.
\end{lemma}
The proof relies on three finite polynomial inequalities verified in Appendix~\ref{app:polynomial} and Section~\ref{sec:verify}:
\begin{equation}\label{eq:7}
\begin{aligned}
 P(z,1)+Q(f(z))-Q(z)/1024 &\ge0 &&(0\le z\le1),\\
 P(z,9/10)-Q(z)/1024 &\ge0 &&(0\le z\le19/20),\\
 E(z)-6Q(f(z)) &\ge0 &&(0\le z\le1).
\end{aligned}
\end{equation}
Splitting $[-\pi,\pi]^{10}$ into $[-\pi/2,\pi/2]^{10}$ and its complement, \eqref{eq:2}, \eqref{eq:7} and monotonicity of $Q\ge0$ give $\lambda^2 P(h,\lambda)+\mu^2 Q(h(2k))-\lambda^2 Q(h)/1024\ge0$ inside the cube ($\mu=\lambda(2k)$) and without the middle term outside; dilation cancels the last term upon integration (Appendix~\ref{app:polynomial}).

\begin{lemma}[Rate bound]\label{lem:rate}
If $p_0\le p<p_c$ and $R\ge r\alpha(1-\theta)$, then
\begin{equation}\label{eq:8}
 \frac{d}{dt}(\chi^3Y)\le-\kappa R\Gamma .
\end{equation}
\end{lemma}
This follows by applying \eqref{eq:5} to $K=J*J*(\tau/\chi)^{*(j-1)}$ for each $j$ (all listed $c_j>0$), summing over $j$, and applying Lemma~\ref{lem:poly} (Appendix~\ref{app:polynomial}).

\begin{proof}[Proof of Proposition~\ref{prop:continuation}]
On $[p_0,p_1]$ we have $r\alpha(1-\theta)\le b$, since $\alpha$ decreases in $p$ and $\theta$
increases in $S$ and decreases in $p$ at fixed $S$ (using $0\le\omega\le1$).
Rewrite the hypotheses as
\begin{equation}\label{eq:9}
 p_0<p_c,\qquad 20(p_1-p_0)b\chi_0 >1,\qquad
 \Gamma_0+\chi_0^4\sum_{j>4}(c_j/c_4)U_j(p_0)
             < \frac{\kappa}{3c_4}\chi_0 b(R_0-b).
\end{equation}
Indeed, the last inequality is equivalent to $R_0>b+3\chi_0^3Y_0/(\kappa b)$.
Until $R=b$, $p=p_1$ or $p=p_c$, whichever occurs first, \eqref{eq:8} and $\chi^3Y\ge0$ give
$\int_{t_0}^t\Gamma\,dt\le\chi_0^3Y_0/(\kappa b)$.
By \eqref{eq:3} and continuity, $R$ cannot reach $b$ on this subcritical interval; nor can
$p$ reach $p_1$ subcritically, because $\frac{d}{dt}(1/\chi)=-R\le -b$ and $t_1-t_0>20(p_1-p_0)$
would force $1/\chi$ below $0$ (so $p_c<p_1=27/500$).
Thus $\int_{t_0}^{t_c}\Gamma\,dt<\infty$. By \eqref{eq:1}, $\lambda\le1$ and $(J*J)(o)=1/20$,
$\frac{d}{dt}\tau^{*3}(o)\le3(J*\tau^{*4})(o)\le3\tau^{*4}(o)\le60\Gamma$,
bounding $\tau_p^{*3}(o)$ uniformly for $p<p_c$; left continuity of $\tau_p(x)$ at $p_c$ (finite-path exhaustion) and monotone convergence give $\nabla(p_c)<\infty$.
\end{proof}

\section{Starting bounds at \texorpdfstring{$p=1/19$}{p=1/19} and proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1}}\label{sec:proof}
Fix $p=p_0=1/19$ and omit the subscript when clear.
We verify \eqref{eq:9} using two subcritical estimates proved in Appendices~\ref{app:dfs}--\ref{app:cost}.
First, simple paths avoiding immediate reversals and four-step squares give $p_0<p_c$ and $\chi_0\le1273/3$, and a stopped depth-first search from $o$ with $oe$ absent bounds $M$, $D$ and the surplus-edge contribution to $1/\chi$ by weighted simple-detour sums (Lemma~\ref{lem:search}, Appendix~\ref{app:dfs}).
Dominating those sums by exact simple-path counts through length $9$ and nonbacktracking walk counts beyond, with simple random walk return probabilities $q_i=\int\lambda^{2i}$ controlling the tails, yields the outward-rounded rational enclosures (Appendix~\ref{app:walks})
\[
 \Gamma_0\le 0.317388273,\qquad 116.676527397<\chi_0\le 1273/3,\qquad R_0>0.812334873 .
\]
Second, to control $h$ in the higher-order terms of \eqref{eq:9}, we prove a Fourier envelope.

\begin{proposition}[Deletion bound]\label{prop:deletion}
At $p=1/19$,
\begin{equation}\label{eq:14}
 (20p-d_*)\chi\sigma h\le (K_*+\epsilon_*\chi)(1-h),
\end{equation}
with positive constants $K_*\le 1.000608083$, $\epsilon_*\le 0.000488259$ and $d_*\le 0.014218484$; in particular, \eqref{eq:14} holds with these numerical values (since $\chi\sigma h\ge0$ and $1-h\ge0$).
\end{proposition}
\noindent\emph{Idea of proof.}
Because $20p=1+19p^2$, conditioning on how the neighbors of $o$ partition into connected clusters when $o$ is removed expresses $J*\tau-\tau$ off $o$ as a leading term producing $(1-h)$ plus corrections coming from short cycles through $o$.
Averaging the resulting Fourier identity over signed coordinate permutations preserves $h$ and $\sigma$ while bounding spatial shifts by $\sigma$ times squared distance.
Appendices~\ref{app:mark}--\ref{app:cost} prove this root equation and averaging bound (Lemmas~\ref{lem:root} and~\ref{lem:avg}) and bound the cycle-deletion errors to obtain \eqref{eq:14} and the stated constants.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:continuation}, it suffices to check $p_0<p_c$ and \eqref{eq:9} at $p_0=1/19$.
Cover the susceptibility range $[116.6,1273/3]$ by 91 short intervals $[X,X']$ (explicit step sizes are listed in Appendix~\ref{app:polynomial}).
On each $[X,X']$ containing $\chi$, put $z_X=(K_*+\epsilon_* X)/(K_*+(\epsilon_*+20p-d_*)X)$; by \eqref{eq:14}, $h\le z_X/(1-(1-z_X)\lambda)$, since this upper envelope decreases in $\chi$.
Expanding by the absolutely convergent negative binomial series and dropping vanishing odd moments bounds the higher-order sum in \eqref{eq:9} by
\[
 (X')^4\sum_{j>4}\frac{c_j}{c_4} z_X^j
 \sum_{i\ge1} q_i\binom{2i+j-3}{j-1}(1-z_X)^{2i-2}.
\]
Because $\lambda^2\le1$, $q_i$ is nonincreasing; beyond $i=10000$ we replace $q_i$ by $q_{10000}$ times the full negative binomial probability sum (which equals $1$, including $z_X^j$).
Evaluating this upper bound over all 91 intervals via Section~\ref{sec:verify} (maximum on $[116.6,116.8]$) gives $20(p_1-p_0)b\chi_0>2.554366985$ and
\[
 \Gamma_0+\chi_0^4\sum_{j>4}\frac{c_j}{c_4}U_j(p_0)
 \le 0.317388273+0.062772532=0.380160805
 <0.382176742<\frac{\kappa}{3c_4}\chi_0 b(R_0-b).
\]
Thus \eqref{eq:9} holds, Proposition~\ref{prop:continuation} applies, and Theorem~\ref{thm:main} follows.
\end{proof}

\section{Computational verification}\label{sec:verify}
Two independent programs (standard library only, running in a few minutes on one core) in the \href{https://github.com/6/clank-lab/tree/percolation-ten-v2/results/percolation-ten}{versioned source archive} (see the archive README for commands, requirements and checksums) verify \eqref{eq:7}, the walk and deletion enclosures, $20(p_1-p_0)b\chi_0>1$, and the 91-interval comparison \eqref{eq:9}.
The first follows the paper directly: it clears denominators on the subintervals of Appendix~\ref{app:polynomial}, counts paths to a fixed neighbor, computes $q_i$ via the recurrence of Appendix~\ref{app:walks}, and checks the walk (Appendix~\ref{app:walks}), distance (Appendix~\ref{app:cost}) and coefficient (Appendix~\ref{app:polynomial}) tables against its calculations and weights using exact rationals with outward rounding.
The second recomputes every bound independently from the weights using Sturm sequences for \eqref{eq:7}, path counts to any neighbor divided by $20$, return probabilities by convolution with directed decimal rounding, and separate tail bounds; because the two programs round differently, their enclosures differ slightly ($0.380160764<0.382179042$ versus $0.380160805<0.382176742$, both with worst cell $[116.6,116.8]$), and both certify a margin of at least $0.002015$.
The written proof covers the probability estimates, the limiting arguments and the reduction to these finite checks.

\begin{appendices}
\section{Search and surplus edges}\label{app:dfs}
Fix $p=p_0=1/19$ and omit the subscript throughout Appendices~\ref{app:dfs}--\ref{app:cost}.
\emph{Appendix notation.}
In Appendix~\ref{app:dfs}: $V,W,\chi'$ are one- and two-edge removal factors, $N$ is discovery depth, $\Xi$ is surplus edges, and $\langle F\rangle$ is the $p^n$-weighted detour sum.
In Appendix~\ref{app:walks}: $B,L,Z$ bound the detour moments of $1,n,\binom n2$; $q_i=\int\lambda^{2i}$; $A_{\rm lat}$ is the lattice adjacency matrix; $\Phi(s)$ and $\mathcal T_{i,j}$ give return counts $d_i$; $C_n^*,\widetilde C_n$ count closed nonbacktracking walks; $T,m,v,w$ enclose $B+L,M,V,W$.
In Appendix~\ref{app:mark}: $\mathcal G,s,g(s),\nu,\mathcal D_k,B_0$ appear in the root equation; $C_*,u,\mathcal H,\mathcal F,A_*,B_*$ appear in the random-mark decomposition.
In Appendix~\ref{app:del}: $s',c_{w'},\beta_{w'}$ govern incident-bond deletions; $i_u,h_u^*,c_u^*$ and $I[\varpi],H[\varpi],\mathfrak C[\varpi]$ count first hits and chords; $F_*,E_*,P_*,G_2$ assemble the bounds.
In Appendix~\ref{app:cost}: $m_2,l_2,m_3,l_3,l_4$ are distance bounds; $\gamma_0,\gamma_1$ and $\Theta_0,\Theta_1,\Theta_2$ evaluate the tail sums.

First, every simple path avoids immediate reversals and four-step
squares. From length two onward, classify a path's suffix as
straight, perpendicular, or perpendicular ending in three steps $a_1,a_2,-a_1$
around a square, with the third taking precedence. The transition matrix of
allowed continuations and a positive vector are
\[
 \mathcal A=\begin{pmatrix}1&18&0\\1&17&1\\1&17&0\end{pmatrix},
 \quad w_*=(3610/9+19/18,3610/9,(19/20)3610/9)^{\mathsf T}.
\]
Indeed, after a turn, one of the 18 turns starts or continues a
three-edge square arc, and in the third case would close a square.
Since $w_*={\bf1}+p\mathcal A w_*$, $p\mathcal A$ contracts
in the $w_*$-weighted supremum norm, even for slightly larger $p$.
A union bound over simple paths proves $p_0<p_c$ and
\[
 \chi\le 1+20p+p^2(20w_{*,1}+360w_{*,2})=1273/3 .
\]

Set $V=(1+pM)/(1+p)$ and $W=2V-1$, and let $\chi'$ be the expected cluster size after removing
one incident bond. Restoring that bond adds $p$ times the expected size of the opposite cluster
when $o\not\leftrightarrow e$, so $\chi=\chi'+p(\chi'-M\chi)$ and hence $\chi'=V\chi$.
Removing two distinct incident edges leaves expected cluster size at most $W\chi$: in a common
sample, a simple path from the root uses at most one of those edges, so the two individual losses
form disjoint subsets of the joint loss. In particular, $W\ge0$.

With the bond $oe$ absent, run a depth-first search from $o$, testing edges to unvisited neighbors
in a fixed order and recursing immediately whenever an edge is open; stop when $e$ is discovered.
Write $N$ for the depth of $e$ in the search tree (or $0$ on failure), define
$\mathbb E_+[X]=\mathbb E[X\mathbf 1_{\rm success}]$, and let $\Xi$ be the number of open edges
in $\mathcal C$ minus $|\mathcal C|-1$ (the surplus edges).
For any function $F$ on simple detours from $o$ to $e$ of odd length $n\ge3$, define the
\emph{detour sum} $\langle F\rangle$ as the sum of $p^n F$ over all such detours; in particular,
$\langle1\rangle$ is the total $p^n$-weight of simple detours from $o$ to $e$.

\begin{lemma}[Stopped search and surplus edges]\label{lem:search}
With $\langle1\rangle$ the weighted detour sum above,
\begin{equation}\label{eq:10}
 M\le W\mathbb E_+(N+1),\qquad
 D\le W^2\mathbb E_+\binom N2+WV\mathbb E_+ N,
\end{equation}
\begin{equation}\label{eq:11}
 1/\chi=(9/19)M+\mathbb E\Xi/\chi,\qquad
 \mathbb E\Xi/\chi\le 10pW\langle1\rangle .
\end{equation}
\end{lemma}

\begin{proof}
All searches terminate almost surely, and these moments are finite by
the second-moment bound in Appendix~\ref{app:prelim}. The discovery path to any discovered
vertex is the lexicographically first simple open path to it:
at the first divergence, an earlier branch avoiding the common
stack prefix would have been explored first, and finished vertices have
no open edges to undiscovered vertices, so such a branch cannot reach
the undiscovered target (including when an earlier neighbor is already finished).
Thus, with a given path forced open, its selection is decreasing in the remaining edges.

For a target vertex, follow a simple path to it from its last visit to
the discovery path. Existence of such a suffix from each attachment vertex,
avoiding the other path vertices, is increasing in the remaining edges,
so the Harris inequality bounds the joint probability by the product
with the selection probability. Every attachment vertex on the path to $e$
lacks at least two incident edges (including the endpoints, since $oe$ is absent).
Summing over target vertices and selected paths gives the first inequality.

For the second inequality of \eqref{eq:10}, first run the search with the site $e$ deleted. Call the
resulting cluster $C'$, and let $P_z$ be the set of vertices discovered strictly before
$z\in C'$. For a set $A$, let $k_e(A)$ count the neighbors
of $e$ in it other than $o$. Separation has conditional probability
$(1-p)^{k_e(C')}$, in which case $A_o=C'$. Write $u_z$ for the probability,
in fresh percolation with $oe$ absent, that $e$ reaches $z$ off $P_z$.

Delete $C'$ in discovery order in the fresh sample; the decrement at
$z$ is at most $u_z W\chi$. Indeed, expose the cluster of $e$ off
$P_z$ and $z$. An affected target vertex must lie outside this cluster, with
an open edge from the cluster to $z$ and (by last exit) a connection from $z$ outside
the cluster. Given the cluster, these two events use independent fresh edges.
The first has average probability $u_z$, and whenever an open edge joins the cluster to $z$, the connection
from $z$ outside lacks at least that edge and the edge to
the search parent in $P_z$ (at $o$, the absent bond $oe$).

Replace the separation factor by the upper bound $(1-p)^{k_e(P_z)}$. For a fixed
discovery path to $z$, the product of its selection indicator, this
factor and $u_z$ is decreasing in the edges off the forced path. In fact, while the
path stays selected, adding edges preserves every earlier discovery:
its earlier path, either a proper prefix or lexicographically earlier at first divergence,
persists, so its new discovery path is no later in lexicographic
order, and discovery order agrees with this order on tree paths (with prefixes
first). If the path was not selected, it remains unselected. Thus the same Harris suffix
bound for $|C'|$ gives a factor $\chi(iW+V)$ at depth $i=i_z$, since the final
vertex lacks at least one edge (also when $i=0$). We obtain
\[
 D\le W\mathbb E\sum_{z\in C'}(i_zW+V)(1-p)^{k_e(P_z)}u_z .
\]

Stop the site-deleted search just as it discovers $z$. All examined
edges touch $P_z$. Restore independent bonds at $e$ except $oe$.
Given the search history, the product after $i_zW+V$ is exactly the probability
that all bonds from $P_z$ to $e$ are closed and $z$ reaches $e$
off $P_z$. In this coupling, the two searches agree through the discovery
of $z$ apart from failed tests toward $e$, and the search from $z$ must then discover
$e$ before returning. Hence these events count at most the proper
ancestors of $e$ in one common search, one at each depth from zero to
$N-1$ on success. This proves \eqref{eq:10}.

We will also need a lower bound on $\chi$. Recall that $\Xi$ is the number
of open edges in $\mathcal C$ minus its size plus one. The expected
number of open edges is $10p\chi(2V-M)$. Indeed, translate each positive-direction
edge to the origin and force it open; summing over the translated
root counts the union of the two clusters with the bond absent. Consequently,
\[
 1/\chi=(9/19)M+\mathbb E\Xi/\chi .
\]

Every surplus edge gives a distinct simple cycle using a spanning
tree. For each translation class of simple unoriented cycles of length
$n+1$, sum over translates and first hits from $o$; deleting the cycle edges at each hit
and translating gives a contribution of at most $(n+1)p^{n+1}W\chi$.
Each class has $n+1$ translates through the origin
and two choices of distinguished incident edge there. Counting these
instead by the 20 possible edges leaves simple detours of length $n$
from $o$ to fixed $e$. Using the detour-sum notation above, this proves \eqref{eq:11}.
\end{proof}

\section{Walk estimates and lower bound on \texorpdfstring{$R$}{R}}\label{app:walks}
We dominate the detour sums of Appendix~\ref{app:dfs} by exact simple-path counts up to length $9$
and by nonbacktracking walk counts for longer paths; denote the moments of $1,n,\binom n2$ under
this weighted majorant by $B,L,Z$. These also bound the corresponding moments of $N$ on success,
since discovery of $e$ requires an open simple path.
Recall $q_i=\int\lambda^{2i}$ is the probability that simple random walk on $\mathbb Z^{10}$
returns to $o$ after $2i$ steps.

For $0<x<p$ the generating function of nonbacktracking paths in
Fourier space is
\[
 \frac{1-x^2}{1+19x^2-20x\lambda}
 =\frac{a(x)}{1-y(x)\lambda},\quad
 a(x)=\frac{1-x^2}{1+19x^2},\quad y(x)=\frac{20x}{1+19x^2}.
\]
Indeed, with adjacency matrix $A_{\rm lat}$, the first three path
matrices are the identity, the adjacency matrix, and $A_{\rm lat}^2-20{\rm Id}$.
Thereafter, each matrix is formed by prepending a step and subtracting 19 times the penultimate
matrix to exclude reversals. Total counts at positive length $n$ are
$20\cdot19^{n-1}$. The return count is $d_i=400^i q_i$. Setting
$\Phi(s)=\sum_{i\ge0}s^i/(i!)^2$ and $\partial=s\,d/ds$, we have
$\partial^2\Phi=s\Phi$, and the multinomial formula gives $d_i=\mathcal T_{i,0}$ where
\[
 \mathcal T_{i,j}=(2i)![s^i]\Phi^{10-j}(\partial\Phi)^j,\quad
 i\mathcal T_{i,j}=(10-j)\mathcal T_{i,j+1}+j(2i)(2i-1)\mathcal T_{i-1,j-1}.
\]
Here $[s^i]$ extracts the coefficient of $s^i$.
For $i>0$, evaluate the recurrence in decreasing order $j=10,\ldots,0$, omitting zero factors,
starting from the single nonzero initial entry $\mathcal T_{0,0}=1$.

Expanding the rational generating function gives the closed nonbacktracking counts at even $n\ge2$ as
$C_n^*=\widetilde C_n-\widetilde C_{n-2}$, where
\[
 \widetilde C_n=\sum_{j=0}^{n/2}(-19)^j\binom{n-j}j d_{n/2-j}.
\]
The path recurrence then gives the neighbor counts for odd $n\ge3$ as
$(C_{n+1}^*+19C_{n-1}^*)/20$. The table below also
lists the counts of simple detours and of their noninitial vertices grouped by lattice
distance from the root.

\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
 & & & \multicolumn{4}{c}{Lattice distance from $o$} \\
\cmidrule(lr){4-7}
$n$ & Nonbacktracking & Simple & $1$ & $2$ & $3$ & $\ge4$ \\
\midrule
3 & 18 & 18 & 36 & 18 & 0 & 0 \\
5 & 1872 & 1206 & 2718 & 2412 & 900 & 0 \\
7 & 206028 & 126972 & 293220 & 321210 & 214668 & 59706 \\
9 & 27891882 & 17138412 & 39597894 & 47498940 & 41529114 & 25619760 \\
\bottomrule
\end{tabular}
\end{center}

To reproduce the table, keep the target axis and all used axes distinguished.
When $j$ such axes are active, try each sign along them and one positive step along
a new axis with multiplicity $2(10-j)$ by signed permutation symmetry.
Reject paths that repeat a vertex, arrive early, or have too few remaining steps
for the lattice distance, and count each successful path and each of
its $n$ noninitial sites with the accumulated multiplicity.

For $i>64$, $q_i\le7/i^5$. Indeed, by spectral symmetry and the
exponential bound on the positive half,
\[
 q_i\le 2\left(\pi^{-1}\int_{[0,\pi]}
    e^{-i(1-\cos s)/5}\,ds\right)^{10}.
\]
On $[0,\pi/2]$, concavity of sine on $[0,\pi/4]$ gives $1-\cos s\ge4s^2/\pi^2$;
Gaussian integration and $\sqrt i\,e^{-i/5}\le1/4$ ($i\ge64$) then bound the bracket by
$\sqrt{5\pi}/(4\sqrt i)+e^{-i/5}/2\le9/(8\sqrt i)$, and
twice $(9/8)^{10}$ is below seven.

The neighbor generating series is the integral against $\lambda$,
and hence equals the sum over $i\ge1$ of $F_i=(1-x^2)y(x)^{2i}q_i/(20x)$.
Using the logarithmic derivative operator $\mathcal L=x\,d/dx$, we have at $x=p$
\[
 F_i=(18/19)q_i,\quad
 \ell_i=\mathcal L\log F_i=(324i-181)/180,\quad
 \mathcal L^2\log F_i=-361/32400-19i/50.
\]
On $[1/20,p]$, the values and first two derivatives are dominated by
a constant times $i^2q_i$, since $y\le1$ and the logarithmic derivatives
grow at most linearly. Thus the endpoint limits give the moments by
monotone convergence on the path side. Multiply $F_i$ respectively by
$1,\ell_i,(\ell_i^2-\ell_i+\mathcal L^2\log F_i)/2$, and subtract the
direct step together with the differences in the table with their corresponding
weights. Moreover, bounding each connection by the full nonbacktracking
series in space yields
\[
 \Gamma\le (18/19)^4\sum_{i\ge1}\binom{2i+1}3 q_i .
\]
Indeed, take the fourth convolution at $x<p$ with the two neighbor
steps, expand $(1-y\lambda)^{-4}$, discard the vanishing odd moments, and
increase $x$ to $p$ by monotone convergence in space and in the
series after factoring out $a(x)^4$.

We sum $N_1=4096$ terms; upper tail bounds for the three moments and the
series before the fourth-power prefactor are, respectively,
\[
 \frac7{4N_1^4},\quad \frac{14}{3N_1^3},\quad
 \frac7{N_1^2},\quad \frac{28}{3N_1}.
\]
These follow by integral comparison with multipliers at most
$1,2i,2i^2,4i^3/3$. Enclose each $q_i$ by rounding up to a multiple
of $1/\mathcal P$ ($\mathcal P=10^{36}$) and subtracting one
unit for a lower bound, using that lower endpoint for negative multipliers in upper sums.
For lower bounds on $B,L$, omit the tails
and deduct $18/(19\mathcal P)$ times $N_1,N_1(N_1+1)$, respectively,
from the upper partial sums. All further upper estimates use upper
endpoints unless stated otherwise, giving
\[
 B\le 0.003387550,\quad L\le 0.012919844,\quad
 Z\le 0.026312786,\quad \Gamma\le 0.317388273 .
\]

Put $T=B+L$. Since $2pT<1+p$, solving \eqref{eq:10} and substituting into \eqref{eq:6} and
\eqref{eq:11} gives the formulas below. The displayed numerical enclosures for $m,v,\rho,\chi$
and $R$ (and the Section~\ref{sec:proof} bounds derived from them) are computed directly from the
exact rational enclosures of $B,L,Z$ and then rounded outward, so they are slightly tighter than
substituting the 9-digit roundings above:
\[
\begin{aligned}
 M&\le m=\frac{(1-p)T}{1+p-2pT},\qquad
 V\le v=\frac{1+pm}{1+p}<0.950736<0.951,\quad W\le w=2v-1,\\
 \rho&\le(1-p)m+pm^2+(1+p)^2w(wZ+vL)\le 0.049900733,\\
 \chi&\ge 19/(9m+10wB)>116.676527397,\qquad R>0.812334873.
\end{aligned}
\]

\section{Root equation and the random mark}\label{app:mark}
Delete $o$ and partition its neighbors into connectivity classes; for each class, let $\mathcal G$
be its cluster, write $s$ for the number of neighbors of $o$ in $\mathcal G$, and put
$g(s)=1-(1-p)^s$. For $x\ne o$, let $s_x$ count the neighbors of $o$ in the cluster of $x$ off $o$
(possibly $0$). Put $s_o=0$ and
\[
 \nu(o)=0,\qquad \nu(x)=20p(J*\tau-\tau)(x)\quad(x\ne o).
\]
Its sum satisfies $\sum_x\nu(x)=20p(1-\tau(e))\le20p(1-p)$.
A superscript on a connection probability denotes the sites deleted in a fresh sample.

\begin{lemma}[Root equation]\label{lem:root}
The difference $\nu$ satisfies
\begin{equation}\label{eq:12}
\begin{aligned}
 \nu(x)&=\mathbb E a_*(s_x)+
 \mathbb E\sum_{\mathcal G}p s(g(s)-p)\tau^{\mathcal G}(o,x)
             -B_0\mathbf1_{x=o},\\
 a_*(s)&=ps-g(s)-p^2(s-1)g(s),\qquad
 B_0=\mathbb E\sum_{\mathcal G}ps(g(s)-p).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Conditioned on the clusters off $o$, the probability of reaching $x\ne o$ from $o$ is $g(s_x)$,
while by independence of the edges incident to $o$, the sum of conditional connection
probabilities from the neighbors to $x$ is $s_x+g(s_x)\sum_{\rm other\ classes}s g(s)$.
Split each $g(s)$ in that sum into $p$ and its excess $g(s)-p$; using $20p=1+19p^2$ (since
$p=1/19$), the baseline contribution gives $a_*(s_x)$.
For each excess term, expose only its cluster $\mathcal G$ off $o$: its exterior and the edges
at $o$ remain fresh, its boundary off $o$ is closed, and for $x\notin\mathcal G$ a simple path
from $o$ to $x$ cannot visit $\mathcal G$. Summing over classes (including the correction at $o$)
yields \eqref{eq:12}.
\end{proof}

For summable $F$, put $\mathcal D_k(F)=\sum_x F(x)(h-\cos(k\cdot x))$. Taking Fourier transforms gives
\begin{equation}\label{eq:13}
 20p\chi\sigma h=(\sum\nu)(1-h)+\mathcal D_k(\nu),\qquad
 \mathcal D_k(\tau(u,\cdot))=\chi h(1-\cos(k\cdot u)).
\end{equation}
Subtracting a nonnegative function from $F$ increases $\mathcal D_k(F)$ by at most its sum times $1-h$.
In Appendix~\ref{app:del}, we bound $\mathcal D_{g'k}(\nu)$ pointwise and average over signed
coordinate permutations $g'$, which preserve $h,\sigma$ and the left side of \eqref{eq:13}.

\begin{lemma}[Signed-permutation averaging]\label{lem:avg}
For every $k\in[-\pi,\pi]^{10}$ and $u\in\mathbb Z^{10}$, averaging over uniform signed
coordinate permutations $g'$ gives
\[
 \mathbb E_{g'}(1-\cos(g'k\cdot u))\le\sigma |u|^2
\]
in the Euclidean norm.
\end{lemma}
\begin{proof}
Averaging over signs leaves $1-\prod_i\cos(k_i u_i)$, which is bounded by
$\sum_i u_i^2(1-\cos k_i)$ by telescoping with factors of absolute value at most $1$ and applying
the multiple-angle inequality $1-\cos(m\alpha)\le m^2(1-\cos\alpha)$.
Averaging over coordinate permutations replaces each $1-\cos k_i$ by $\sigma=1-\lambda$.
\end{proof}

Put $C_* = p^2(1-p)^2$. Direct evaluation for
integers $0\le s\le20$ gives
\[
 0\le C_*\binom s2-a_*(s)\le C_*\binom s3/20 .
\]

We use the pair term and charge the subtracted mass below. For distinct
neighbors $y,z$ (called the terminals), the event that $y,z,x$ are connected off $o$ decomposes disjointly
over possible marks $u\ne o$ as follows.

Delete $o,u$ and expose the union $\mathcal H$ of the clusters of
$y,z$ there (omitting a terminal equal to $u$), their internal
edges, the closed boundary off $o,u$, and the edges from $u$ to
$\mathcal H$. Require a simple path from $y$ to $z$ through $u$ off
$o$ (determined since each arm after $u$ lies in $\mathcal H$) and require $u$ to reach $x$ off
$\mathcal F=\mathcal H\cup\{o\}$. All edges off $\mathcal F$ are
fresh, so in expectation this contributes $\tau^{\mathcal F}(u,x)$
times the path indicator.

For existence, let $\mathcal U$ be the union of simple paths between
the terminals off $o$, and follow a simple path from $x$ to its first
hit $u$ of $\mathcal U$ (possibly $x$ itself). Fix a terminal path
through $u$. If the predecessor of $u$ could reach this path off
$o,u$, going from $u$ to the predecessor and continuing simply to the
first other point of the fixed path and replacing the intervening
segment would put the predecessor in $\mathcal U$, a contradiction.
Thus the prefix before $u$ avoids $\mathcal H$.

Conversely, the two requirements imply connectivity. Every point
of $\mathcal U$ except $u$ lies in $\mathcal H$ by following an arm
to a terminal. Since $x$ is outside $\mathcal H$, every path from $x$
to either terminal off $o$ visits $u$ (including when $x=u$).
For another candidate in $\mathcal U$, appending an arm from $u$ to a
terminal avoiding that candidate (empty if $u$ is a terminal)
contradicts separation there and proves uniqueness.

Call this case A. In case B, corresponding to the second term of \eqref{eq:12}, take $u=o$
and $\mathcal F=\mathcal G$. Divide its coefficient by $\binom s2$
for $s\ge2$, noting that size one contributes zero; the coefficient
per pair lies in $[0,2p^2(1-p)]$, since $g(s)-p\le(s-1)p(1-p)$.
We keep this random coefficient until after discarding nonpositive
terms in the upper bound on $\mathcal D_k$.
This order matters only in case B, where the coefficient multiplies a
bound of either sign before that deletion.

For the remaining nonnegative costs, close each simple open witness
from $y$ to $z$ off $o$ by two formal bonds at $o$, giving a
simple cycle of length $n+1$ in which only the $n-1$ witness bonds need be
open. In both cases we keep the original forbidden set $\mathcal F$.

\begin{itemize}
\item In B the mark is $o$. Even when $s>2$, each of the $\binom s2$
  pairs has at least one witness in $\mathcal G$. Charging its share
  to every such witness therefore covers the whole class cost.
  The two endpoints are forbidden. Any further neighbor in the
  class is either on this cycle, contributing a chord at $o$, or
  joins it by a branch in $\mathcal G$ up to the first hit (Appendix~\ref{app:del}).
\item In A count every witness through the unique mark $u$. On a fixed
  cycle this allows all $n$ nonroot vertices as marks. Both cycle
  neighbors of $u$ lie in $\mathcal F$. If $u$ is adjacent to $o$,
  then $uo$ is a closing bond when $u=y$ or $u=z$. Otherwise $uo$
  lies off the cycle and $o$ is an extra forbidden neighbor counted
  by the chord term $c_u^*$ in Appendix~\ref{app:del}. The fresh connection from $u$
  avoids $o$ in either case, even if $x$ is itself a neighbor of
  $o$ off the cycle.
\end{itemize}
We sum over all witnesses without conditioning on a choice among them.
As in \eqref{eq:11}, summing unoriented cycles through
$o$ for rotation-invariant costs gives ten times the detour sum
with weights adjusted from $p^n$ to the witness probability $p^{n-1}$.
Thus the respective multipliers are
\[
 A_*=10p(1-p)^2,\qquad B_*=20p(1-p),\qquad B_0\le B_*\langle1\rangle.
\]
In sums over cycles and a second marked vertex we may interchange
the two roots by translation after summing orientations.

\section{Accounting for deletions}\label{app:del}
For fixed $\mathcal F$, let $s'$ count the neighbors of $u$ in it.
Delete those incident bonds first. For one such bond $uw'$, the
loss in the connection probability to $x$ is $p c_{w'}(x)$, where $c_{w'}(x)$ is
the probability, in its absence, that $w'$ reaches $x$ separately from $u$.
Write $\beta_{w'}(x)$ for the probability that all three are connected
in that law. Conditioning on the bond gives
\[
 (1-p^2)c_{w'}(x)=\tau(w',x)-p\tau(u,x)-(1-p)\beta_{w'}(x).
\]

For any $s'\le 20$ deleted incident bonds at $u$, the individual single-bond losses are pairwise
disjoint: in a common sample, a site $x$ lost by deleting bond $uw'$ alone has every simple open path
from $u$ to $x$ beginning with $uw'$, so no site can be lost individually by two distinct bonds at $u$.
Hence deleting all $s'$ bonds reduces the connection probability by at least $\sum_{w'}p c_{w'}(x)$.
Any further joint loss requires
two open initial bonds whose endpoints reach $x$ off $u$, since
otherwise a single deletion would suffice. Its total mass is at most
$\chi\binom{s'}2p^2(m_2+l_2)$, where $m_2,l_2$ bound the path sum
and length-weighted path sum between sites at lattice distance two
(Appendix~\ref{app:cost}). The sum runs over unordered pairs of deleted
bonds, and these bounds include the axial displacement $(2,0,\ldots)$
as well as $(1,1,0,\ldots)$. Indeed, join the endpoints by a simple path off $u$ and attach $x$ at
a last visit; for each fixed path the suffix avoids its edges, so
independence supplies the factor $\chi$ per attachment. This argument
also works for fixed trees and empty suffixes.

Next, delete the sites of $\mathcal F$. For each further lost target vertex $x$,
take a simple path from $u$ and stop at its first hit of $\mathcal F$. The
prefix has length at least two, and for a fixed prefix the suffix from
the hit avoids the prefix edges; its summed cost is therefore at most
$V\chi\le v\chi$ by Appendix~\ref{app:walks}, since one incident edge is unavailable.

In $\mathcal D_k$, begin with the shift at $u$. When subtracting the
single-bond losses, discard the nonpositive shifts at $w'$. This leaves at
most $1+20p^2/(1-p^2)$ times the shift at $u$, together with
$\sum_{w'}\mathcal D_k(\beta_{w'})/20$, since $p/(1+p)=1/20$.
In the latter sum, drop the negative part $-(1-h)\sum_x\beta_{w'}(x)$.
Against $1-\cos(k\cdot x)$, count all simple detours from $u$ to
$w'$ together with a fresh connection from each last attachment $z'$.
After averaging by Lemma~\ref{lem:avg}, each attachment contributes at most
$\chi(1-h+h\sigma |z'|^2)$, where we use
$|z'|^2\le2|u|^2+2|z'-u|^2$. This uses pointwise domination only
against nonnegative weights.

\paragraph{Counting first hits.} From a cycle vertex $u$ to other vertices
of the cycle, count all simple paths of length $\ell\ge2$ that internally
avoid the cycle. Denote their total $p^\ell$ weight by $i_u$, and the
sum with extra factor $\ell$ by $h_u^*$. Let $c_u^*$ count chords
at $u$, namely other adjacent cycle sites beyond the two cycle
neighbors. For $\varpi=1,n,n-1$ write
\[
 I[\varpi]=\langle\varpi i_o\rangle,\quad
 H[\varpi]=\langle\varpi h_o^*\rangle,\quad
 \mathfrak C[\varpi]=\langle\varpi c_o^*\rangle .
\]
We omit the argument when the weight is one. These symbols denote exact sums; in the final bounds for
$K_*,\epsilon_*,d_*$, we replace each sum separately by an upper
bound from Appendix~\ref{app:cost} after collecting the terms with
nonnegative multipliers.

If the first hit lies off the cycle, follow a branch inside the
exposed clusters from it to the first cycle vertex reached (which
exists by construction of the clusters). The branch misses the
witness edges, and its interior and starting point are forbidden,
so concatenating it with the prefix gives a simple path as counted
above. For a hit on the cycle, take the empty branch. In case A, no
nonempty branch can end at $o$.

Fix the cycle, mark, path and split at prefix length $a'\ge2$.
The prefix lives in the fresh sample, while the witness and branch live in the
original sample. Conditional on a compatible exposure, the fresh prefix costs $p^{a'}$
and its suffix costs at most $v\chi$ after summing over $x$, whereas incompatible
exposures contribute zero. Having bounded the conditional cost,
we drop the requirement that the prefix interior avoid $\mathcal F$
before taking the union bound. The exposure requires the $n-1$ witness
edges and $\ell-a'$ disjoint branch edges to be open, which has probability
at most $p^{n-1+\ell-a'}$; thus the combined power is
$p^{n-1+\ell}$ even for the random forbidden set. For a given path of length $\ell\ge2$, there are
$\ell-1$ possible splits $a'\in\{2,\ldots,\ell\}$. We bound the split count by $\ell$ except when
the path ends at $o$ in case A: since no nonempty branch in case A ends at $o$, only the single
split $a'=\ell$ is possible there, removing an excess of $\ell-1$ from the $\ell$ count. Summing
over all $n$ nonroot marks $u$ by rerooting gives $H[n]$ before this subtraction; reversing paths
ending at $o$ identifies them bijectively with paths starting at $o$ and subtracts $\ell-1$ per
path, i.e., $H-I$. Combining cases A and B therefore gives
\[
 v\chi\bigl(A_*(H[n]-(H-I))+B_*H\bigr)
 =v\chi\bigl(A_*(H[n-1]+I)+B_*H\bigr).
\]

For additional forbidden neighbors beyond the two cycle neighbors, we
use $c_u^*+i_u/p$; in particular, when $u$ is adjacent to $o$
off the cycle, $o$ counts as a chord endpoint at $u$. Indeed, for a forbidden neighbor off the cycle, use the same branch
and add a formal first edge from $u$, dividing out $p$. Thus bounds
on the total coefficients, incident bonds and unordered incident pairs are
\[
\begin{aligned}
 F_* &= A_*L+B_*B,\\
 E_* &=2F_*+A_*(I[n]/p+\mathfrak C[n])+B_*(I/p+\mathfrak C),\\
 P_* &=F_*+(21/2)(E_*-2F_*).
\end{aligned}
\]
Here $E_*-2F_*$ is the displayed extra term, and
$\binom{s'}2\le1+(21/2)(s'-2)$ for $2\le s'\le20$.

For the triple correction to \eqref{eq:12}, choose a pair and a third neighbor,
dividing by three, and join the pair by a simple witness off $o$.
The third neighbor either lies on it (a chord, of formal length one) or reaches it
by a branch counted by $i_o/p$ with the formal first edge. The tree
off $o$ has $n+\ell-1$ vertices, and attaching $x$ at a last visit costs at most
$\chi$ per vertex. This yields a total mass of at most
$\chi A_*(H+I[n-1]+p\mathfrak C[n])/(60p)$.

Write $G_2$ for an upper bound on the sum, in detour brackets, of the
squared Euclidean distances of all detour vertices from $o$. The
shift at $u$ contributes at most $A_*G_2$ in units of $\chi h\sigma$,
since case B has zero displacement. In the $\beta$ term, there are
at most 20 incident edges per mark, and the detours for each have at
most $L+B$ attachments in total weight. We have used $s'\le20$ both for
$1+s'p^2/(1-p^2)$ and for the $2|u|^2$ term; elsewhere $E_*$
bounds the sum with the actual multiplicity $s'$.

Combining all contributions to $\mathbb E_{g'}\mathcal D_{g'k}(\nu)$ from \eqref{eq:12}
and the preceding paragraphs gives
\[
\begin{aligned}
 \mathbb E_{g'}\mathcal D_{g'k}(\nu)
 &\le B_0(1-h)
  + \Bigl[\underbrace{v\bigl(A_*(H[n-1]+I)+B_*H\bigr)}_{\text{site deletions}}
  + \underbrace{A_*(H+I[n-1]+p\mathfrak C[n])/(60p)}_{\text{triple correction}} \\
 &\qquad\qquad\qquad
  + \underbrace{P_*p^2(m_2+l_2)}_{\text{joint bond deletions}}
  + \underbrace{E_*(L+B)/20}_{\beta\text{ mass}}\Bigr]\chi(1-h) \\
 &\quad + \Bigl[\underbrace{A_*G_2\bigl(1+20p^2/(1-p^2)\bigr)}_{\text{shift at }u}
  + \underbrace{(40A_*G_2(L+B)+2G_2E_*)/20}_{\beta\text{ shifts}}\Bigr]\chi\sigma h .
\end{aligned}
\]
Averaging \eqref{eq:13} over signed coordinate permutations $g'$ (which preserve $h$ and $\sigma$),
using $\sum\nu\le B_*$ and $B_0\le B_*B$, and moving the $\chi\sigma h$ term to the left-hand side
yields \eqref{eq:14}, where we may substitute any valid separate upper bounds in
\[
\begin{aligned}
 K_* &= B_*(1+B),\\
 \epsilon_* &= v\big(A_*(H[n-1]+I)+B_*H\big)
 + A_*(H+I[n-1]+p\mathfrak C[n])/(60p)\\
 &\quad +P_*p^2(m_2+l_2)+E_*(L+B)/20,\\
 d_* &= A_*G_2(1+20p^2/(1-p^2))
       +(40A_*G_2(L+B)+2G_2 E_*)/20 .
\end{aligned}
\]

\section{Evaluation of the deletion bounds}\label{app:cost}

\paragraph{Distance bounds.} The four rows of the following table bound
$i_u,h_u^*$ per endpoint before imposing cycle avoidance. The first
row excludes the direct step. The other rows use nonbacktracking
walks. All arithmetic uses the rational bounds, not the rounded values displayed.

\begin{center}
\begin{tabular}{lll}
\toprule
Lattice distance & Weight & Length weighted \\
\midrule
1 & $B$ & $L$ \\
2 & $m_2\le 0.006721991$ & $l_2\le 0.017401421$ \\
odd $\ge3$ & $m_3\le 0.001269140$ & $l_3\le 0.005352348$ \\
even $\ge4$ & $m_3$ & $l_4\le 0.006494574$ \\
\bottomrule
\end{tabular}
\end{center}

Subtract $2p^2$ and $4p^2$, respectively, per cycle, since both two-step
paths around it are excluded (and are distinct even on a square). For an axial
endpoint $(2,0,\ldots)$, the true nonbacktracking sum is no greater
than the bound at $(1,1,0,\ldots)$, so we subtract the same $p^2$ from
both sides per excluded path, and likewise $2p^2$ with length weight.

To prove the table, expand the generating function in Appendix~\ref{app:walks} in ordinary walks $J^{*k'}$. At $x=p$,
the weight is $18/19$ and logarithmic differentiation gives the extra length multiplier
$9k'/10-19/180$. At nonzero
displacements, the term $k'=0$ vanishes, and the bounds below dominate the
series through one derivative uniformly on $[1/20,p]$, since the
multiplier grows at most linearly.

At fixed even lattice distance at least two, or odd lattice distance at least three,
each ordinary walk probability is bounded by the
value at two or three distinct unit coordinates, respectively. Indeed, conditioning
on step counts along the axes lets us reduce an absolute coordinate by
two by binomial unimodality. Conditional on steps outside two axes,
the sum and difference of their coordinates evolve as independent simple
walks; at fixed sum we can therefore balance the coordinates, and a pair
of ones can be reduced to two zeros by reducing the sum. Reducing to
the desired distance and then spreading repeated units to unused axes gives the claim, and
also proves maximality at zero for even times and at a single
neighbor for odd times. For even distance at least four, taking one
step first and applying the odd bound gives $l_4=l_3+9m_3/10$.

For $2i$ steps to two units and $2i-1$ steps to three units, the
probabilities are respectively
\[
 v_i'=\frac{10}9\big((1+1/(2i+1))q_{i+1}-q_i/10\big),\qquad
 w_i'=\frac54\big((1+1/i)v_i'-q_i/5\big).
\]
Indeed, insert two or three distinct cosines into the walk integral.
Integrating a sine derivative gives
$\int\sin^2 k_1\,\lambda^{2i}=10q_{i+1}/(2i+1)$ and
$\int\sin^2 k_1\cos k_2\,\lambda^{2i-1}=10v_i'/(2i)$, and
expanding $\lambda$ times one or two cosines yields the formulas.
Both probabilities are bounded by $q_i$ by maximality and the last
step of a return. We sum through $N_2=512$, taking upper endpoints
for positive terms and lower endpoints for subtractions, add the mass and
length tails from Appendix~\ref{app:walks}, and round the four bounds upward to multiples
of $1/\mathcal P$ before forming $l_4$.

\paragraph{Displacements.} Each directed cycle rooted at $o$ with a marked
vertex splits into two ordered nonbacktracking arms to the mark. With
weight $p$ per edge, the sum over all arm pairs of their squared
displacement is
\[
 (18/19)^2\sum_{i\ge1}(2i)(2i+1)q_i/6 .
\]
Indeed, integrate the squared Fourier gradient of the walk series
by Parseval's identity, using $\int|\nabla\lambda|^2\lambda^{2i-2}=q_i/(2i-1)$
via integration by parts since the Laplacian of $\lambda$ is $-\lambda$. Expand
first below $p$ and pass to the endpoint as in Appendix~\ref{app:walks}, adding at most
$7/(2N_2^2)$ beyond 512. We next remove degenerate arm pairs of total length $2$ and $4$ that do not
correspond to simple cycles.
At total length $2$, the only arm-length pair is $(1,1)$: $20$ choices of a neighbor $u$ of $o$,
each with $|u|^2=1$, giving a subtraction of $20p^2$.
At total length $4$, arm-length pairs $(1,3)$ and $(3,1)$ each have $20$ choices of the length-$1$
arm (with $|u|^2=1$) and $18$ nonbacktracking continuations of length $3$ returning to $o$,
contributing $2\cdot20\cdot18\cdot1=720$ before multiplying by $p^4$.
Arm-length pairs $(2,2)$ reach either one of $20$ axial sites at $|u|^2=4$ (each having $1$ arm of
length $2$, contributing $20\cdot1^2\cdot4=80$) or one of $4\binom{10}{2}=180$ nonaxial sites at
$|u|^2=2$ (each having $2$ arms of length $2$, hence $2^2=4$ ordered pairs, contributing
$180\cdot4\cdot2=1440$). Thus all length-$4$ arm pairs contribute $(720+80+1440)p^4=2240p^4$.
By contrast, the $20\cdot18=360$ oriented four-step squares through $o$ each have three nonroot
vertices with squared distances $1+2+1=4$, contributing $360\cdot4p^4=1440p^4$.
Subtracting the excess $(2240-1440)p^4=800p^4$ and dividing by
$20p$ to fix the closing direction and omit its weight gives
$G_2\le 0.027541373$.

\paragraph{Signed coefficients.} For $n\le9$, apply the distance rows to
the vertex counts in Appendix~\ref{app:walks}, using the last row for both parities at
distance at least four; for chords, take the distance-1 column minus twice the
simple count. For $n\ge11$, the $(n+1)/2$ odd targets include two
neighbors and $c_o^*$ chords; we apply the odd distance-three bound to
the others, and the distance-two bound to all $(n-1)/2$ even targets.
In either column, write $t_1,t_2,t_3$ for the first three row bounds,
with $k_*=1,2$ respectively. This gives the upper cost per cycle
\[
 \gamma_0+\gamma_1 n+(t_1-t_3)c_o^*,\qquad
 \gamma_0=2(t_1-t_3)-2k_*p^2+(t_3-t_2)/2,\quad \gamma_1=(t_2+t_3)/2 .
\]
The affine part is nonnegative at 11 and increasing, and $t_1\ge t_3$.
For chords, split the cycle into two ordered simple detours of lengths $a_1,a_2$
to the other chord endpoint, ignoring mutual avoidance. There are 20
directions, canceling the normalization for the fixed closing direction,
and the lengths sum to $n+1$, so we divide by $p$. Bounds for the tail
chord sums with weights $1,n,n-1$ are therefore obtained from
\[
 B^2/p,\quad (2LB-B^2)/p,\quad (2LB-2B^2)/p
\]
by removing products with length sum at most ten, which are known exactly
from Appendix~\ref{app:walks}, with the same weights. These expressions increase in both
moments on the enclosure since $L>2B$ throughout.

For the affine part, use the same dominating measure as in Appendix~\ref{app:walks}.
Remove the exact short contributions from the enclosures for
$B,L,2Z+L$, leaving tail moments $\Theta_0,\Theta_1,\Theta_2$ (with only an upper
bound needed for the last). For weight $\varpi=c_0+c_1 n$ equal to
$1,n$ or $n-1$, evaluate
\[
 c_0\gamma_0\Theta_0+(c_1\gamma_0+c_0\gamma_1)\Theta_1+c_1\gamma_1\Theta_2.
\]
Choose the lower endpoint for each negative coefficient and the
upper endpoint otherwise after collecting like terms, and add
the corresponding chord upper bound times $t_1-t_3$. In particular,
$H[n-1]$ and $I[n-1]$ use this computation directly, without subtracting
separately bounded totals.

After multiplying by one billion and rounding up, the four terms in $\epsilon_*$
(in display order) are at most $409976,57008,3031,18247$. Rounding only after
summation gives
\[
 \epsilon_*\le 0.000488259,\qquad d_*\le 0.014218484,\qquad
 K_*\le 1.000608083 ,
\]
completing the proof of Proposition~\ref{prop:deletion}.

\section{Polynomial coefficients and proofs of \texorpdfstring{Lemmas~\ref{lem:poly} and~\ref{lem:rate}}{Lemmas 1 and 2}}\label{app:polynomial}
\begin{proof}[Proof of Lemma~\ref{lem:poly}]
Recall from Section~\ref{sec:continuation} that all listed $c_j,a_j$ are positive with $c_j=0$ for
$j<4$ and $Q(0)=0$, so $E\ge0$ and $Q$ is nonnegative and nondecreasing on $[0,1]$.
Outside the central cube $[-\pi/2,\pi/2]^{10}$, some $\cos k_i\le0$, so $\lambda\le9/10$.
The Harris inequality gives $\tau(x+e_i)\ge p\tau(x)$; weighting by $1-\cos(k\cdot(x+e_i))$ and
summing gives $1-h\ge p(1-h\cos k_i)\ge1/20$. Since $E\ge0$, $P$ decreases in its second variable,
so the second inequality in \eqref{eq:7} applies.
Inside the central cube, $0\le\lambda\le1$ and $\mu=\lambda(2k)$ satisfies
$\mu^2\ge\lambda^2(1-6(1-\lambda))$: for $\lambda\ge5/6$ the double-angle formula gives
$\mu\ge4\lambda-3>0$ and $(4\lambda-3)^2-\lambda^2(6\lambda-5)=3(1-\lambda)^2(3-2\lambda)\ge0$,
while below $5/6$ the right side is nonpositive.
Since $Q\ge0$ is nondecreasing on $[0,1]$, \eqref{eq:2} gives
$\mu^2 Q(h(2k))\ge\lambda^2(1-6(1-\lambda))Q(f(h))$.
Using $P(h,\lambda)=P(h,1)+(1-\lambda)E(h)$ and the first and third inequalities of \eqref{eq:7}
yields inside the cube
\[
 \lambda^2 P(h,\lambda)+\mu^2 Q(h(2k))-\lambda^2 Q(h)/1024\ge0 .
\]
Outside the cube the same bound holds without the middle term.
Dilation of the central cube cancels the last term exactly upon integration.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rate}]
Take $K=J*J*(\tau/\chi)^{*(j-1)}$ in \eqref{eq:5} for each $j$ (all listed $c_j>0$); both sign conditions hold
since $\widehat K=\lambda^2h^{j-1}$. Thus
\[
 \frac{dU_j}{d\log\chi}\le j\left(\frac1r\int\lambda^3h^{j+1}-U_j\right),
\]
because the derivative contribution before \eqref{eq:5} is $j\sum K\dot\tau/(R\chi^2)$ and
$\int\lambda^3 h^{j+1}\ge0$ by spatial convolution. Summing over $j$ and applying
Lemma~\ref{lem:poly} gives $\frac{dY}{d\log\chi}+3Y\le-\kappa U_4$.
Since $U_4=\Gamma/\chi^4$, multiplying by $\chi^3\dot\chi/\chi=\chi^3 R\chi$ yields \eqref{eq:8}.
\end{proof}

For the polynomials in Section~\ref{sec:continuation}, unlisted coefficients vanish.
To verify \eqref{eq:7} on each subinterval $[\gamma_-/\delta_0,\gamma_+/\delta_0]$, substitute
$z=(\gamma_-+\gamma_+ x)/(\delta_0+\delta_0 x)$ with $x\ge0$
and multiply by $(\delta_0+\delta_0 x)^{60}$; direct binomial expansion checks that all 61 coefficients are
nonnegative. We split $[0,1]$ at $0,32,48,56,60,62,63,64$ over $64$ for the first and third
inequalities, and use $[0,19/20]$ for the second (the third is immediate on $[0,1/2]$), checking
14 lists of 61 coefficients in all; right endpoints follow by continuity.
The first two blocks below give the coefficients $c_j$.
\begin{center}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}
\toprule
$j$ & $c_j$ & $j$ & $c_j$ & $j$ & $a_j$ \\
\midrule
4 & 1,000,000 & 14 & 1,296,397,062 & 7 & 434,957,402,749 \\
5 & 2,282,920 & 15 & 6,928,502,566 & 16 & 1,700,579,599,714 \\
7 & 150,854,932 & 25 & 62,247,242,315 & 25 & 186,474,685,793 \\
9 & 470,755,098 & 26 & 47,101,725,860 & 26 & 61,470,119,995 \\
10 & 570,454,402 & 59 & 264,115,709,434 &  &  \\
\bottomrule
\end{tabular}
\end{center}

For the 91-interval cover in Section~\ref{sec:proof}, we partition the susceptibility range from the
lower bound rounded down to tenths ($116.6$) up to $1273/3$ into intervals $[X,X']$ using step $0.2$
for $X<125$, step $1.5$ for $125\le X<150$, and step $\lfloor 10X/30\rfloor/10$ for $X\ge150$.

\section{Finite-box limits, differentiation and \texorpdfstring{Proposition~\ref{prop:joining}}{Proposition 2}}\label{app:prelim}
The Harris inequality~\cite{Harris,FKG} extends to bounded monotone functions on the infinite
lattice by conditioning on increasing finite edge sets and applying bounded martingale
convergence; the van den Berg--Kesten inequality~\cite{BK} extends to path events by finite-box
exhaustion.

\begin{proof}[Proof of Proposition~\ref{prop:joining}]
Expanding by \eqref{eq:1} gives \eqref{eq:4}.
Here $\Delta\ge0$: exposing one cluster when $o\not\leftrightarrow e$ leaves an exterior connection bounded by
the unrestricted connection with $oe$ absent, in either order.
Positive semidefiniteness makes the first term in \eqref{eq:4} nonnegative.
The Harris inequality applied to $\{o\leftrightarrow e\}$ and connection to at least one root gives
$\zeta\ge S(\xi_0+\xi_1+\zeta)$, hence $\zeta\ge\omega\psi$.
Since $\langle\!\langle\psi,\psi\rangle\!\rangle_K\ge\langle\!\langle\tau^{[0]},\tau^{[1]}\rangle\!\rangle_K$
by positive semidefiniteness, \eqref{eq:4} yields \eqref{eq:5}.
For $K\equiv1$ the first term in \eqref{eq:4} vanishes, and exposing $A_o$ in the first product
defining $\Delta$ (and reversing roots in the second) shows $\langle\!\langle\Delta\rangle\!\rangle_1=\chi^2 D$,
giving \eqref{eq:6}.
\end{proof}

To prove \eqref{eq:2}, expand the double sum in $h(k)=\chi^{-1}\sum_x\tau(x)e^{ik\cdot x}$ and
translate each first site to $o$, giving $h(k)=\mathbb E_{\rm bias}|\phi(k)|^2\in[0,1]$. Choosing
$\vartheta$ so that $e^{-i\vartheta}\phi(k)=|\phi(k)|$ and averaging
$\Re(e^{-2i\vartheta}e^{2ik\cdot x})=2(\Re(e^{-i\vartheta}e^{ik\cdot x}))^2-1$ over $\mathcal C$
gives $|\phi(2k)|\ge 2|\phi(k)|^2-1$ by convexity; taking positive parts, squaring and applying
Jensen's inequality yields \eqref{eq:2}.

To prove \eqref{eq:1} and $\ell^1$-differentiability of $\tau_p$ on $(0,p_c)$, apply Russo's
formula~\cite{Russo} in a finite box, differentiating in each bond. By monotonicity, the
difference between forcing a bond open and forcing it closed is the probability that it is
pivotal; multiply by $(1-p)/20$. For the connection from $o$ to $z$, orient each pivotal bond
from the endpoint joined to $o$ with that bond absent; translating this endpoint to $o$ gives
the summands of \eqref{eq:1} for the two orientations in translated boxes. They converge for each
edge by exhaustion of connection events, and BK dominates them (including the step factor) by
products of two full connection probabilities times $1/20$. On any compact subcritical interval,
evaluating these products at the upper endpoint gives a sum over edges and $z$ of at most
$\chi^2$ at the upper endpoint. Dominated convergence in the integrated finite-box formula
therefore yields \eqref{eq:1}, and the limit is continuous by the same bound. Coupling via
independent uniform $[0,1]$ labels on bonds (open when the label is at most $p$), only the
clusters of the roots at the upper endpoint and the bonds touching them matter; almost surely
this set is finite and has no tie at a fixed time. This proves differentiability in $\ell^1$,
hence termwise differentiation of $\chi$, finite convolution powers and $U_j$. Closing all bonds
incident to either root gives $R>0$ by \eqref{eq:1}.

For the exhaustion step at the end of Proposition~\ref{prop:mergers}, integrate
$\dot R_\Lambda\ge -3(\chi/\chi_\Lambda)^2\Gamma$ over $[t_1,t_2]$ and exhaust by cubes.
At an interior site, the first-derivative formula averages the product of the two neighboring
cluster sizes when $o\not\leftrightarrow e$. These converge in mean as boundary distance grows, by coupling with
the full clusters and domination by their size product, which is integrable even at the upper
endpoint $t_2$ by Cauchy--Schwarz and the bound $\mathbb E|\mathcal C|^2\le\chi^3$ (from the
three-point tree bound in Proposition~\ref{prop:mergers}). Boundary fractions vanish, so
$\chi_\Lambda\to\chi$ and $\dot\chi_\Lambda\to\dot\chi$ by \eqref{eq:1} summed over target
vertices. Since $\chi_\Lambda\ge1$ and $\chi,\Gamma$ are bounded on $[t_1,t_2]$, dominated
convergence gives \eqref{eq:3}.
\end{appendices}

\end{document}